\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=28mm,bottom=29mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{xcolor,fancyhdr}
\definecolor{navy}{RGB}{26,53,77}
\definecolor{teal}{RGB}{0,87,90}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={Cayley diameters for a cycle and a partial reflection},
 pdfauthor={Niqi Ao},bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\newcommand{\en}{\mathcal E}
\newcommand{\cD}{\mathcal D}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Alt}{Alt}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\dist}{dist}
\renewcommand{\epsilon}{\varepsilon}
\allowdisplaybreaks[1]
\title{\bfseries\color{navy}Cayley diameters for a cycle\\ and a partial reflection}
\author{Niqi Ao\\[2pt]\small University of Melbourne}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
On $\Z/n\Z$ let $\tau$ be the shift by one and let $w_E$ negate the elements of a symmetric set $E$ of nonzero residues, fixing the remaining points. For prime $n=p$ and every nonempty proper $E\subsetneq\F_p^\times$ of this form, we prove that the undirected Cayley diameter with generators $\tau,w_E$ is $O(p^2(\log p)^{20})$. A weighted version allows the two permutations to be given by words in another generating set. For odd $n$ and $E=\{\pm 2^j:0\le j\le k\}$ with $B=2^k\le n/8$, we obtain the sharp order $\Theta(n\log n+n^2/B)$. The prime-degree proof uses expansion on a space of differences and the joint implementation of translated 3-cycles. For the powers of two, commutators of ordered products implement a whole layer of disjoint 3-cycles in linear word length.
\end{abstract}

\section{Introduction}
How much can the diameter of a Cayley graph change if we keep one generator fixed and replace the other by a conjugate? Consider a cyclic arrangement of $n$ points with a distinguished origin. We may rotate by one place in either direction or simultaneously interchange a prescribed collection of pairs equidistant from the origin. Even when the number of pairs is fixed for each $n$, their positions can change the diameter by a factor of order at least $n/(\log n)^3$ along the primes.

Write $X=\Z/n\Z$, with $n$ odd, and let $E=-E\subseteq X\setminus\{0\}$. Set
\[
  \tau_t(x)=x+t,\qquad \tau=\tau_1,\qquad
  w_E(x)=\begin{cases}-x&x\in E,\\x&x\notin E.\end{cases}
\]
Put $S_E=\{\tau,\tau^{-1},w_E\}$ and $G_E=\langle S_E\rangle$. For a symmetric generating set $S$ of $G$, let $\ell_S(g)$ denote word length and let $\diam(G,S)=\max_{g\in G}\ell_S(g)$. All letters have unit cost. Products act from right to left, and $[g,h]=ghg^{-1}h^{-1}$. We use natural logarithms unless the base is indicated.

\begin{theorem}[Arbitrary symmetric support]\label{thm:main}
Let $p$ be an odd prime and $\varnothing\ne E=-E\subsetneq\F_p^\times$. Then $G_E$ is $A_p$ if $|E|/2$ is even and $S_p$ if $|E|/2$ is odd. Uniformly in $E$,
\[
               \diam(G_E,S_E)\ll p^2(\log p)^{20}.
\]
More generally, let $G\le\Sym(\F_p)$ have symmetric generating set $S$ and contain $\tau,w_E$ in the same labeling. Let $a=\ell_S(\tau)$, $b=\ell_S(w_E)$. Let $F$ be one of minimum size among $E$ and $\F_p^\times\setminus E$ and put $D=|F-F|$. For an absolute constant $C$,
\begin{equation}\label{eq:weighted}
       \diam(G,S)\le 1+C p^2\left(a(\log p)^{20}
                      +\frac{b}{D}(\log p)^8\right).
\end{equation}
\end{theorem}

In particular, when $D$ has order $p$, the second permutation may cost order $p$ while the shift costs one. The power of $p$ in the uniform bound is sharp. For example, $E=\{\pm 2^{-1}\}$ gives an adjacent transposition up to translation.

\begin{theorem}[Dyadic support]\label{thm:dyadic}
Let $n\ge9$ be odd, $B=2^k\le n/8$ with $k\ge0$, and $E_B=\{\pm 2^j:0\le j\le k\}$. Then $G_{E_B}$ is $A_n$ for $k+1$ even and $S_n$ for $k+1$ odd. With absolute implied constants,
\begin{equation}\label{eq:sharp}
       \diam(G_{E_B},S_{E_B})=\Theta\left(n\log n+\frac{n^2}{B}\right).
\end{equation}
\end{theorem}

For any fixed $1<c\le2$, taking the largest power of two at most $n^{2-c}$ gives diameter $\Theta(n^c)$ for all sufficiently large odd $n$. At $B\asymp n$ the order is $\Theta(n\log n)$, the minimum possible order for a bounded number of generators of $A_n$ or $S_n$.

\begin{corollary}\label{cor:ratio}
For every sufficiently large prime $p$ there are two partial reflections $v,w$ of the same cycle type, each moving $O(\log p)$ points, such that $\langle\tau,v\rangle=\langle\tau,w\rangle=G$ and
\[
 \frac{\diam(G,\{\tau,\tau^{-1},v\})}
      {\diam(G,\{\tau,\tau^{-1},w\})}\gg\frac{p}{(\log p)^3}.
\]
\end{corollary}

\subsection{Context and method}
Babai, Kantor and Lubotzky \cite[Theorems 2.1 and 2.2]{BKL} constructed generating pairs of diameter $O(n\log n)$ for the symmetric and alternating groups. Bass and Sudborough \cite{BS} studied small sets of prefix reversals. Chen and Skiena \cite{CS} treated sorting by fixed-length reversals, including circular arrangements. Here the support may be disconnected and we charge for every unit shift. For an adjacent transposition and the two shifts, Uskov et al.\ \cite{LRX} give the exact diameter $n(n-1)/2$ for $n\ge4$. The transposition at $B=1$ in Theorem~\ref{thm:dyadic} has its endpoints two steps apart.

Babai, Beals and Seress \cite{BBS} proved a polynomial diameter bound under a small-support hypothesis. Buci\'c, He and Ku\v{c}er\'ak \cite{BHK} obtained a polynomial bound for arbitrary generating sets. We use the classical operation of taking a commutator with a conjugate. Here we need to produce the conjugating word with few occurrences of the partial reflection. We will only spread a point over a set of size comparable to the smaller support, while fixing another point.

Section~\ref{sec:routing} gives a common routing argument. Section~\ref{sec:binary} proves the sharp dyadic result by direct construction. For Theorem~\ref{thm:main}, Section~\ref{sec:scan} reduces the word length estimate to constructing certain 3-cycles. The difference set of $F$ enters twice. It bounds the number of conflicts when translated words are evaluated together, and it bounds from below the number of offsets reachable in two steps. The two effects cancel in the cost of the translations. Sections~\ref{sec:cut}--\ref{sec:finish} construct the cycles and complete the proof.

\section{Routing with translated triples}\label{sec:routing}
Work in $X=\Z/n\Z$ with $n\ge9$. For a symmetric set of steps $H\subseteq X\setminus\{0\}$ generating $X$, fix for each $s\in H$ a triple $T_s=\{0,s,z_s\}$ of distinct points. A \emph{round} for $s$ implements a product of 3-cycles on any collection of pairwise disjoint translates of $T_s$, with orientations chosen separately. A layer on any other fixed triple has the same meaning. A round is an accounting unit. Its word length will be established separately in each application.

\begin{lemma}\label{lem:connected}
If a finite family of triples is connected by intersections, the 3-cycles on those triples generate the alternating group on their union.
\end{lemma}
\begin{proof}
Add triples in a connected order. Suppose all even permutations of the old set are available. With two old points and one new point, conjugation and inversion give all triples involving the new point and two old points, since even permutations act transitively on unordered pairs of a set of size at least three. With one old point and two new points $a,b$, conjugation gives $(x,a,b)$ for every old $x$. For distinct old $x,y$ use
\[
                   (x,a,b)(y,a,b)^{-1}=(x,a,y).
\]
We can now add $a$ and then $b$ by the preceding case. The induction starts with a single triple.
\end{proof}

\begin{lemma}[Two moving entries]\label{lem:transport}
Let $0,u,v$ be distinct. Suppose $u$ and $v$ can each be reached from zero in at most $l$ steps of $H$, with at most $t$ distinct signed steps in the two paths together. A layer on $\{0,u,v\}$ can be implemented in $O((1+t)(1+l))$ rounds.
\end{lemma}
\begin{proof}
Choose a tree on nine vertices containing zero in the connected graph with step set $H$. To each of its eight edges attach a suitable translate of a triple $T_s$ containing that edge. Their union $W$ contains zero and has between nine and seventeen points. Lemma~\ref{lem:connected} gives $\Alt(W)$. On disjoint translates of $W$ one may perform arbitrary, independently prescribed even permutations in a bounded number of rounds. Indeed, each has an expression of length at most $17!$ in the eight cycles and their inverses, by taking a shortest path in the finite group. Pad the expressions with identities. At each position perform the entries for each of the eight edges together.

Write $x$ for a center of a desired triple. Choose distinct $a_0,b_0$ among the tree vertices outside $\{0,u,v\}$. Start with the cycles on $x+\{0,a_0,b_0\}$, in the desired orientations. We shall move the second entry from offset $a_0$ to $u$, fixing $0,b_0$, and then the third from $b_0$ to $v$, fixing $0,u$. Prepend the corresponding tree path back to zero to each given path. The resulting set $\mathcal D$ of signed steps has size at most $t+16$, and each path has length at most $l+8$.

Color the centers so that within each color, for each set $Q$ in the list
\[
              W\cup\{u,v\},\qquad W+T_s\quad(s\in\mathcal D),
\]
the translates $x+Q$ are pairwise disjoint. For each $Q$ one need only exclude differences in $Q-Q$, of bounded size. Greedy coloring takes $O(1+t)$ colors. Fix one class $I$. In particular $(I-I)\cap(W-W)=\{0\}$.

Consider a step from offset $r$ to $r+s$. Write $f,g$ for the two offsets being held fixed, and $P=(I+f)\cup(I+g)$. Maintain the moving entry of center $x$ in $(x+r+W)\setminus P$. This holds initially since $0\in W$ and by the first coloring condition. Choose $z_x\in W$ so that
\[
                  (x+r+z_x+T_s)\cap P=\varnothing .
\]
For a given fixed offset and a given element of $T_s$, two excluded choices of $z_x$ would differ by an element of $(I-I)\cap(W-W)$. At most six choices are therefore lost. Similarly $x+r+W$ contains at most two points of $P$. An even permutation in this copy of $W$ moves the entry to $x+r+z_x$ while fixing those points. The copies are disjoint. Apply the step triples oriented to advance by $s$. They are mutually disjoint by the coloring for $W+T_s$, and the entry is now in $(x+r+s+W)\setminus P$.

At the end of each path use the last copies of $W$ to move to the exact destination. The destination is outside $P$ by the first coloring condition. If $V$ is the resulting permutation for the two paths, conjugating the initial cycles by $V$ gives precisely the required layer on this class. The intermediate actions on other points thus disappear. Each step takes a bounded number of rounds, and the same is true in reverse. Finally concatenate the color classes, whose final triples are disjoint.
\end{proof}

\begin{lemma}[Switches and parity]\label{lem:switches}
Every even permutation of $X$ is a product over at most two stages of each scale $h=2^j<n$, $j\ge0$. Each stage uses a bounded number of layers on triples $\{0,u,v\}$ with
\[
                        u,v\in\{1,h,h+1,2h+1\}\pmod n.
\]
\end{lemma}
\begin{proof}
Use a Bene\v{s}-type recursion \cite{Benes}. With representatives $0,\ldots,n-1$, at scale $h$ allow any subset of the disjoint switches
\[
       (a,a+h),\qquad 0\le a<n-h,\qquad 0\le a\bmod 2h<h.
\]
Every permutation can be implemented with two switch layers per scale, first increasing in scale and then decreasing.

To see this, pair consecutive input positions and do the same at the output. Leave a last singleton when the size is odd. Form a bipartite multigraph on the input and output parts, with one edge per token joining its input part to its output part. Its components are even cycles and, in odd size, one odd-length path between the singletons. Color edges alternately, starting and ending that path in color zero. The first and last layers can now send color zero through even positions and color one through odd positions. Recurse in parallel on the two classes. Their steps double and shorter networks are padded in the middle by empty layers. This proves the claim by induction from a single position.

\emph{Parity.} For an even target $P_1\cdots P_m$, write $e_i$ for the parity of $P_1\cdots P_i$, with $e_0=e_m=0$. Put $\theta=(0\ 1)$. Replace $P_i$ by $\theta^{e_{i-1}}P_i\theta^{e_i}$. These corrections cancel in the product. For a layer of scale $h$, take the candidate $q=(0\ h)$ whether selected or not. With $e=e_{i-1}$ and $f=e_i$, the corrected layer is
\[
       (\theta^e q^e)\ (q^e P_i q^f)\ (q^f\theta^f).
\]
The middle factor is an even submatching, as $q$ commutes with every candidate. Each outside factor is trivial or a triple on $0,1,h$.

\emph{Pairing the switches.} List all candidates $q_i$ by increasing left endpoint. Pair the selected indices consecutively. For a pair $i<j$, use
\[
                    q_i q_j=\prod_{r=i}^{j-1}(q_r q_{r+1}).
\]
These index intervals do not overlap. Group factors by parity of $r$ and by the gap $g$ of consecutive left endpoints, either $1$ or $h+1$. Each of the four classes consists of disjoint translates of one double transposition. Write $(a\ b)(c\ d)=(a\ c\ b)(a\ c\ d)$ and execute the two columns separately.
All offsets in these columns belong to $\{0,h,g,g+h\}$ relative to the first endpoint. The two parity corrections also have the claimed form.
\end{proof}

\begin{proposition}\label{prop:generalroute}
If the Cayley graph of the additive group $X$ with step set $H$ has diameter $d_H$, every element of $A_n$ can be implemented in $O(d_H(\log n)^2)$ rounds.
\end{proposition}
\begin{proof}
For each offset take a shortest representation as a sum of steps, minimizing also the number of distinct steps. The subset sums of those distinct steps are all different. Otherwise cancel the common steps of two equal subset sums. If their sizes differ, replacing the longer side shortens the representation. If they have the same size, replace copies of one side by the other until some type disappears. This introduces no new type and contradicts minimality. Thus at most $\lfloor\log_2 n\rfloor$ types are used per path. Apply Lemma~\ref{lem:transport} to the layers of Lemma~\ref{lem:switches}.
\end{proof}

\section{The dyadic family}\label{sec:binary}
In this section $n,B,E_B$ are as in Theorem~\ref{thm:dyadic}. Write $w=w_{E_B}$ and $w_s=\tau_s w\tau_{-s}$, using a subscript that is a residue for a translate, and a set for a support. The supports of $w$ and $w_{2B}$ meet only at $B$. In fact
\[
                         [w_{2B},w]=(-B,B,3B).
\]
Its translates give consecutive triples in the cyclic order of step $2B$, since $\gcd(2B,n)=1$. Lemma~\ref{lem:connected} gives $A_n\le G_{E_B}$. The sign of $w$ proves the group assertion.

\subsection{A linear cost for a layer}
The following construction allows overlap among the factors of each of two ordered products. We control the intersections \emph{between} the two products.

\begin{lemma}\label{lem:batch}
Fix $y\in\{1,2,4,\ldots,B\}$. Any product of disjoint translates of
$(y, y+2B,-y)$, each with either orientation, costs $O(n)$ letters.
\end{lemma}
\begin{proof}
\emph{Partition.} Treat the two orientations separately. Use integer representatives $0\le t<n$ for the translation centers. Split them into consecutive intervals of length $\max(1,\lfloor B/2\rfloor)$, truncating the last interval. Within each interval group the centers by
\[
                 \lfloor 2t/y\rfloor\pmod 8 .
\]
Fix one resulting set $I$. For distinct $t,s\in I$, we have $0<|t-s|< B/2$ and $\dist(t-s,4y\Z)<y/2$. Put
\[
 a_t=t+y,\quad b_t=a_t+2B,\quad c_t=a_t+4B,\quad d_t=t-y .
\]
Use increasing $t$ in written order. Inverses always use reverse order.
\[
 L=\prod_{t\in I} w_{a_t+B},\qquad
 R=\prod_{t\in I} w_{a_t+3B},\qquad
 U=\prod_{t\in I} w_t .
\]
\emph{First commutator.} The two factors indexed by $t$ meet only at $b_t$ and act on the triple as $(a_t\ b_t)$ and $(b_t\ c_t)$. A factor of $L$ and a factor of $R$ at distinct centers have disjoint supports. Indeed every positive number in $2B+E_B-E_B$ is at least $B/2$, by the gap below $B$ in the list of powers (and directly for $B=1$). Moreover, no other factor of $L$ or $R$ touches this triple. The relevant offsets are $\pm B+(t-s)$ or $\pm 3B+(t-s)$, none in $E_B$. These comparisons hold modulo $n$ since all the supports involved in this interval lie in the image of a single integer interval of width less than $n$. On the complement of the triples the supports of $L$ and $R$ are disjoint. Hence
\[
                      A=[R,L]=\prod_{t\in I}(a_t\ b_t\ c_t).
\]
\emph{Second commutator.} The product $U$ fixes $b_t,c_t$ and interchanges $a_t,d_t$. Indeed $w_s$ for $s\ne t$ could touch $a_t$ or $d_t$ only if $t-s=\pm y\pm 2^j$. A nonzero integer of this form has distance at least $y/2$ from $4y\Z$, by considering $2^j<y$, $2^j=y$ and $2^j>y$. In the last case the difference is an odd multiple of $y$. This contradicts the partition. The offsets $b_t-s,c_t-s$ lie strictly between $B$ and $n-B$. Thus $UAU^{-1}$ replaces $a_t$ by $d_t$ on each triple. It follows that
\[
 [A,U]=A(UAU^{-1})^{-1}=\prod_{t\in I}(a_t\ b_t\ d_t).
\]
\emph{Cost.} For integer lifts $s_i$ use
\[
 w_{s_1}\cdots w_{s_m}=\tau^{s_1}w\tau^{s_2-s_1}w\cdots\tau^{s_m-s_{m-1}}w\tau^{-s_m}.
\]
Relative to its interval start, each monotone list in $L,R,U$ stays within $5B$, has $O(B)$ entries and total variation $O(B)$. There are at most eight classes and a bounded number of such lists, including reversed lists, per interval. Thus the output for the interval starting at $q_i$ has the form $\tau^{q_i}V_i\tau^{-q_i}$ with $\ell_{S_{E_B}}(V_i)=O(B)$. Concatenate these words in increasing interval order. The intervening translations have total cost at most $2n$, including the initial and final translations. There are $O(n/B)$ intervals, giving $O(n)$ letters in all. The requested final triples are disjoint, so classes and intervals can be processed in this order.
\end{proof}

\subsection{Upper and lower bounds}
\begin{proof}[Proof of Theorem~\ref{thm:dyadic}]
Use position $i$ for the point $2i\bmod n$. This changes labels only. In these positions Lemma~\ref{lem:batch} supplies any disjoint layer of translates of either orientation on
\[
             T_y=\{0,y,y+B\},\qquad y=1,2,4,\ldots,B,
\]
in $O(n)$ letters. Indeed translate the original triple by $y$ before dividing by two. For a negative step use $T_{-y}=T_y-y$, which contains $0,-y$.

\emph{Cost.} In a stage of Lemma~\ref{lem:switches} at scale $h$, all required offsets lie in $\{0,1,h,h+1,2h+1\}$ modulo $n$. Each uses at most $1+2h/\min(h,B)$ steps of types $1,\min(h,B)$. Lemma~\ref{lem:transport} and Lemma~\ref{lem:batch} give a cost $O(n(1+h/B))$ per layer. Summing the geometric progression gives
\[
           O\!\left(n\sum_{2^j<n}(1+2^j/B)\right)
             =O(n\log n+n^2/B).
\]
If $G_{E_B}=S_n$, an odd target needs at most one extra $w$.

\emph{Counting.} A ball of integer radius $r$ contains at most $\sum_{j=0}^r3^j$ elements. Since $|G_{E_B}|\ge n!/2$, the diameter is $\Omega(n\log n)$.

\emph{Displacement.} Let $d$ be the cycle distance on $X$ in the original labels. For a permutation $\pi$ put $M(\pi)=\sum_x d(x,\pi x)$. The triangle inequality and a change of variables give $M(gh)\le M(g)+M(h)$. Moving all shifts in a word to its right end writes the result as a product of $m$ translates $w_s$ followed by a shift $\tau^a$, where $m$ counts the occurrences of $w$. Hence
\[
      M(\pi\tau^{-a})\le m M(w),\qquad M(w)=4\sum_{j=0}^k 2^j=4(2B-1).
\]
Take $\rho(x)=-x$. If $\rho$ is odd, multiply it on the left by $(0\ 1)$, obtaining in either case an even target $\pi$. For every $a$, multiplication by two permutes $X$, so
\[
 M(\pi\tau^{-a})\ge M(\rho\tau^{-a})-2
 =\sum_{x\in X}d(0,a-2x)-2=\frac{n^2-1}{4}-2 .
\]
Thus the diameter is also $\Omega(n^2/B)$. The two lower bounds together prove the theorem.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ratio}]
Let $n=p$ be a sufficiently large odd prime. Take $B$ to be the largest power of two at most $p/8$ and put $r=1+\log_2 B$. Compare $w=w_{E_B}$ with $v=\prod_{j=1}^r(j,{-j})$. Both have exactly $r$ transpositions. The supports of $v$ and its translate by $2r$ meet only at $r$, so the corresponding commutator supplies consecutive triples of step $2r$. Both pairs generate the same group $G$. The involutions are conjugate in $G$. Indeed, if $G=A_p$ and a conjugator carrying $v$ to $w$ is odd, multiply it on the right by a constituent transposition of $v$. This changes its parity and preserves the conjugacy relation. Put $D_v=\diam(G,\{\tau,\tau^{-1},v\})$. As $M(v)=2r(r+1)$ in the displacement notation above and $B>p/16$, we obtain
\[
 D_v\ge\frac{(p^2-1)/4-2}{2r(r+1)},\qquad
 \frac{D_v}{\diam(G,S_{E_B})}=\Omega\!\left(\frac{p}{(\log p)^3}\right).
\]
\end{proof}

\begin{remark}
Formula~\eqref{eq:sharp} holds up to constants depending on $L$ if the retained powers include $1,B$ and consecutive retained exponents differ by at most $L$. Lemma~\ref{lem:batch} still works at all retained scales. In a layer with $h<B$ repeat the largest retained step below or equal to $h$ at most $2^L$ times to travel $h$. The lower bound uses only the upper bound $M(w)\le 8B$. The parity now depends on the number of retained powers.
\end{remark}

\section{The cost of translating a word}\label{sec:scan}
We turn to Theorem~\ref{thm:main}. We first record the generation assertion for all primes. The quantitative argument below also gives generation for sufficiently large primes without this preliminary observation.

\begin{lemma}\label{lem:gp}
Under the hypotheses of Theorem~\ref{thm:main}, $G_E$ contains $A_p$.
\end{lemma}
\begin{proof}
Necessarily $p\ge5$. Let $\iota(x)=-x$ and $J=\langle G_E,\iota\rangle$. This group is transitive of prime degree and hence primitive. In $J$, the element $\iota$ is the product of $w_E$ and $\iota w_E$, two nonidentity elements with disjoint supports. By the classification in \cite[Theorem 2.17]{GP}, a primitive group with such a decomposable element contains the alternating group unless its degree is a power of two or a proper power $d^t$ with $d\ge5$, $t\ge2$. Both exceptions are excluded here. Also $\iota$ inverts $\tau$ and commutes with $w_E$, so $G_E$ is normal of index at most two in $J$. Thus $G_E$ contains $[J,J]=A_p$.
\end{proof}

Use $F,D,a,b$ from Theorem~\ref{thm:main} and put
\[
             m=|F|,\qquad w=w_F,\qquad w_t=\tau_t w\tau_{-t}.
\]
We have $2\le m\le(p-1)/2$. We work temporarily with $\tau^{\pm1},w$ as formal letters in $\Sym(\F_p)$. A word has \emph{shift sum} equal to the sum of the signed shift exponents modulo $p$. Pushing all shifts to the right rewrites a word of shift sum zero as a product of $w_t$'s, one for each occurrence of $w$. This counts occurrences only. We do not yet charge the cost of the shifts. The shift sum and the number of occurrences of $w$ modulo two both vanish on a formal commutator and are preserved under conjugation.

If $F$ is the complement of $E$ in $\F_p^\times$, then $w=\iota w_E$. In any completed word with an even number of occurrences of $w$, substitute $\iota w_E$ and move the copies of $\iota$ to the right. They reverse the signs of shifts, commute with $w_E$ and cancel at the end. Thus the formal cost with weights $a,b$ bounds the actual word length, even if $\iota$ is unavailable in $G$.

\begin{lemma}[Scanning the translates]\label{lem:scan}
Suppose a 3-cycle is expressed as a product of an even number $L$ of letters $w_t$. A layer on its support can be implemented in $S$-length
\[
                            O(pa L^3D+pb L).
\]
\end{lemma}
\begin{proof}
Treat orientations separately, reversing the word for the inverse. Let the successive indices of the word be $t_i$ and let $R=\bigcup_i(t_i+F)$. Then $|R-R|\le L^2D$. Color the translation centers so that the sets $x+R$ are disjoint within each color. At most $L^2D+1$ colors suffice by the difference bound. Words for centers of one color can be reordered by column, since every pair of letters from different centers commutes.

In column $i$ we need one $w_{x+t_i}$ per center of the color. In increasing order of the representatives of $x+t_i$, the shifts between the letters telescope. Starting at zero and completing the circuit costs $pa$ in shifts. There are $O(L^3D)$ columns over all colors, whereas each translated word contributes exactly $L$ insertions of $w$, at most $pL$ overall. The ordering is legitimate since the final triples for distinct colors are disjoint. The total number of insertions is even, so the complement argument applies after the scan.
\end{proof}

\begin{proposition}\label{prop:reduce}
Assume $p\ge11$. Suppose for each $s\in H=2\cdot F=\{2y:y\in F\}$ there is a 3-cycle on a triple containing $0,s$, expressed using an even number of at most $L$ letters $w_t$. Then
\[
 \diam(G,S)\ll 1+p^2(\log p)^2\left(aL^3+\frac{b L}{D}\right).
\]
\end{proposition}
\begin{proof}
We use the Cauchy--Davenport inequality \cite{Davenport}, namely $|U+V|\ge\min(p,|U|+|V|-1)$ for nonempty subsets of $\F_p$. Since $F=-F$, we have $H+H=\{2z:z\in F-F\}$, of size $D$. Iterating the inequality gives
\[
                d_H\le 2\left\lceil\frac{p-1}{D-1}\right\rceil=O(p/D).
\]
Proposition~\ref{prop:generalroute} gives $O((p/D)(\log p)^2)$ rounds for $A_p$. Apply Lemma~\ref{lem:scan} to each round. If $G=S_p$, one odd generator of $S$ suffices to correct parity.
\end{proof}

It remains to obtain $L=O((\log p)^6)$, with no density assumption on $F$. We will first spread differences by words fixing one point, then construct a single 3-cycle and extend its available steps.

\section{A graph on nonzero differences}\label{sec:cut}
For $d\in\F_p$ write $a_d=|\{x\in F:x+d\notin F\}|$. This is half the size of the symmetric difference between $F$ and $F-d$. We have $a_{-d}=a_d$ and $a_{d+e}\le a_d+a_e$. Each $a_d$ with $d\ne0$ is positive, since a nonzero period in $\F_p$ would force $F=\F_p$.

For $x\in F$ define the permutation
\[
 f_x(d)=w(x+d)-w(x)=
 \begin{cases}
 -d& x+d\in F,\\
 d+2x& x+d\notin F.
 \end{cases}
\]
It fixes zero and equals $\tau_x w\tau_x$. In particular $f_x^{-1}=f_{-x}$. On $\Omega=\F_p^\times$ let $P$ be the transition matrix of $f_x$ for uniform $x\in F$, with rows indexed by starting points. This is symmetric and stochastic. The contributions from $x+d\notin F$ give the symmetric matrix
\begin{equation}\label{eq:cross}
 W(d,u)=\frac1m\,\1_{\{(u-d)/2\in F,\ (u+d)/2\notin F\}},
 \qquad r_d=\sum_{u\in\Omega}W(d,u)=a_d/m.
\end{equation}
The output $d+2x$ cannot be zero on this event. We have $0\le W\le P$ entrywise. Sampling $x$ in the support makes the normalization in \eqref{eq:cross} independent of the ambient density.

\begin{lemma}[Few approximate periods]\label{lem:period}
For $Y\subset\F_p$ of size $0<f\le0.53p$, let
\[
       A_u(Y)=\{d\in\F_p:|Y\setminus(Y-d)|\le u\}.
\]
If $1\le u\le f/8$, then $|A_u(Y)|\le1+11u$. For $0\le u<1$ only zero occurs.
\end{lemma}
\begin{proof}
Write $jA$ for a $j$-fold sumset and let $j=\lfloor f/(4u)\rfloor\ge f/(8u)$. Subadditivity gives $jA_u(Y)\subseteq A_{f/4}(Y)$. The latter has at most $4f/3<p$ elements, since $\sum_d |Y\cap(Y-d)|=f^2$ and each such overlap is at least $3f/4$. Thus $1+j(|A_u(Y)|-1)\le4f/3$ by Cauchy--Davenport, which suffices. The last assertion follows from the absence of nonzero periods.
\end{proof}

\begin{lemma}[Expansion for small sets]\label{lem:cut}
There are absolute constants $\epsilon,c>0$ such that for $C\subseteq\Omega$ with $1\le |C|\le\epsilon m$,
\begin{equation}\label{eq:cut}
               W(C,\Omega\setminus C)\ge c\sum_{d\in C}r_d .
\end{equation}
Here $W(U,V)$ denotes the sum over $U\times V$.
\end{lemma}
\begin{proof}
Fix $\eta=10^{-4}$, then an integer $J\ge2$ with $(1+\eta)^{J-1}>50J$, and take $\epsilon=1/(2000J)$. Put $k=|C|$, $R=mW(C,\Omega\setminus C)$ and $A_u=A_u(F)$. Since $mW$ has entries at most one,
\[
                           \sum_{d\in C}a_d\le R+k^2 .
\]
It suffices to show $R\ge 10^{-6}k^2$. Assume the contrary and set $C'=C\cap A_{2k}$. Each deleted row sends more than $k$ units of $mW$ outside $C$. Thus $|C\setminus C'|\le R/k$, $|C'|\ge(1-10^{-6})k$, and
\begin{equation}\label{eq:leak}
         mW(C',\Omega\setminus C')\le R+k|C\setminus C'|\le 2R.
\end{equation}

\emph{A smoothing measure.} Put $Q=C'\cup\{0\}$. For $1\le j\le J$, subadditivity and Lemma~\ref{lem:period} give
\[
           jQ\subseteq A_{2jk},\qquad |jQ|\le1+22jk,
\]
since $2Jk\le m/8$. As $|Q|\ge k/2$, some $1\le j<J$ satisfies $|(j+1)Q|\le(1+\eta)|jQ|$. Otherwise $|JQ|>50J|Q|$, a contradiction. Let $\nu$ be uniform on $jQ$. Both $jQ$ and $jQ+t$ lie in $(j+1)Q$ for every $t\in C'$. With $(\tau_t\nu)(x)=\nu(x-t)$ we obtain
\[
                \|\tau_t\nu-\nu\|_1\le2\eta\quad(t\in C').
\]
Use counting measure for norms and convolution. Since $\nu$ is supported on $A_{2Jk}$, the function $g=\1_F*\nu$ satisfies
\[
             0\le g\le1,\qquad \|g-\1_F\|_1\le4Jk<m/100 .
\]

\emph{The reflection identity.} For fixed $d\in C'$, the positive entries $x$ of $\1_F(\cdot)-\1_F(\cdot+d)$ pair bijectively with the negative entries $-x-d$, by symmetry of $F$. Their difference $u=2x+d$ is exactly the output in \eqref{eq:cross}. Convolving one signed pair with $\nu$ costs at most $2\eta$ in $\ell^1$ if $u\in C'$ and at most two otherwise. There are at most $k^2$ internal pairs over these rows, and at most $2R$ external pairs by \eqref{eq:leak}. Hence
\begin{equation}\label{eq:uppergrad}
        \sum_{d\in C'}\|g(\cdot+d)-g\|_1\le 2\eta k^2+4R .
\end{equation}

\emph{Level sets.} For $1/4\le s\le3/4$, put $Y_s=\{g>s\}$. Each point of $Y_s\triangle F$ accounts for at least $1/4$ in $\|g-\1_F\|_1$, so
\[
                  0.96m\le |Y_s|\le1.04m<0.53p .
\]
If $k\ge64$, Lemma~\ref{lem:period} with $u=k/64$ leaves at least $k/2$ directions of $C'$ outside $A_u(Y_s)$. Each contributes more than $2k/64$ to the sum of symmetric differences. If $k<64$, every direction in $C'$ contributes at least two. Integrating over this half-unit interval and using
\[
  \|g(\cdot+d)-g\|_1=\int_0^1 |Y_s\triangle(Y_s-d)|\,ds
\]
gives a lower bound $k^2/128$ for the left side of \eqref{eq:uppergrad}, a contradiction. This proves \eqref{eq:cut} with $c=10^{-6}/(1+10^{-6})$.
\end{proof}

\section{Spreading while fixing one point}\label{sec:spread}
Keep $\epsilon,c$ from Lemma~\ref{lem:cut}, and put $k_0=\lfloor\epsilon m\rfloor$, $\gamma=\epsilon/64$. In this section take $m$ above a sufficiently large absolute threshold. Call a direction $d\in\Omega$ good if $a_d\ge\gamma m$.

\begin{lemma}\label{lem:good}
From every nonzero direction one can reach a good direction in $O(\log p)$ applications of maps $f_x$ with $x\in F$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:period} fewer than $k_0$ directions are not good. Start from a singleton and at each step adjoin every neighbor in the support of $W$. As long as all reached directions fail to be good, Lemma~\ref{lem:cut} applies. By symmetry the sum of $r_d$ on the new vertices is at least the weight crossing the cut. Thus the reached weight increases by a factor at least $1+c$. It starts at least at $1/m$ and is at most $p$. Each edge is realized by some $f_x$.
\end{proof}

To convert these pointwise paths into one distribution on words we use a simple separation argument.

\begin{lemma}\label{lem:tests}
Let a family of pseudometrics on $N\ge2$ points separate every distinct pair by at least $R>0$ in some member of the family. If $h=\lfloor\log_2 N\rfloor$, there are a point $z$ and at most $h$ members such that every other point has distance at least $R/(2h+1)$ from $z$ in at least one selected member.
\end{lemma}
\begin{proof}
Otherwise build a binary tree of depth $h+1$ starting with any label. At a node of depth at most $h$ take as children its label and a different point closer than $R/(2h+1)$ to that label in all metrics chosen at strict ancestors. This is possible by the negation of the conclusion. Choose at the node a metric separating its children by $R$. Any two leaves are separated in the metric chosen where their paths first split, since after the split each path has at most $h$ more changes of distance less than $R/(2h+1)$. This gives $2^{h+1}>N$ distinct labels.
\end{proof}

\begin{proposition}\label{prop:mix}
Set $M=k_0/4$. For each $x\in\F_p$ there is a random word $V_x$ fixing $x$, using arbitrary shifts and at most $O((\log p)^4)$ occurrences of $w$ in every realization, such that
\[
       \Prob(V_x y=z)\le 1/M\qquad(y,z\ne x).
\]
\end{proposition}
\begin{proof}
Take $h=\lfloor\log_2 p\rfloor$. For permutations $u$ given by shifts and at most $C_0\log p$ occurrences of $w$, consider the pseudometrics
\[
                   \rho_u(y,z)=a_{u(z)-u(y)} .
\]
They are pseudometrics by subadditivity and symmetry. Translate the first point of any ordered pair to zero and apply Lemma~\ref{lem:good} to the second point. For a suitable absolute $C_0$ this proves separation with $R=\gamma m$.

Take the point $z_0$ and tests of Lemma~\ref{lem:tests}. For each test $u$ replace it by $\tau_{-u(z_0)}u\tau_{z_0}$, which fixes zero. Their uniform average on $\Omega$ is a doubly stochastic matrix $K$ with
\begin{equation}\label{eq:tests}
 K(d,\cD)\ge 1/h,\qquad
 \cD=\{e\in\Omega:r_e\ge\gamma/(2h+1)\}.
\end{equation}
Put $K_s=(K+K^{\mathsf T})/2$ and $T=(2I+P+K_s)/4$. The matrix $T$ is symmetric, stochastic and positive semidefinite, since $P,K_s$ are symmetric contractions. The transposed kernels are realized by inverse words.

For a symmetric stochastic matrix $L$ put
\[
 \en_L(f)=\langle f,(I-L)f\rangle=\tfrac12\sum_{d,e}L(d,e)(f_d-f_e)^2.
\]
Let $f\ge0$ be supported on at most $k_0$ points. Apply \eqref{eq:cut} to the superlevel sets of $f^2$ and integrate. By Cauchy--Schwarz, $W\le P$ and symmetry,
\[
 c\sum_d r_df_d^2
 \le \tfrac12\sum_{d,e}W(d,e)|f_d^2-f_e^2|
 \le\left(2\en_P(f)\sum_d r_df_d^2\right)^{1/2}.
\]
It follows that $\en_P(f)\gg h^{-1}\sum_{e\in\cD} f_e^2$. Next sum $f_d^2\le2(f_d-f_e)^2+2f_e^2$ against $K(d,e)$ with $e\in\cD$. Using \eqref{eq:tests} and the column sums gives
\[
 h^{-1}\|f\|_2^2\le4\en_{K_s}(f)+2\sum_{e\in\cD} f_e^2 .
\]
Together these inequalities imply $\en_T(f)\gg h^{-2}\|f\|_2^2$.

Starting from a point mass, let $z$ be the current probability vector and $f=(z-1/k_0)_+$ coordinatewise. This $f$ has support of size at most $k_0$ and $\|z-f\|_2^2\le1/k_0$. While $\|z\|_2^2>4/k_0$ we have $\|f\|_2\ge\|z\|_2/2$ and
\[
 \|z\|_2^2-\|Tz\|_2^2\ge\en_T(z)\ge\en_T(f)\gg h^{-2}\|z\|_2^2 .
\]
The first inequality uses the spectrum in $[0,1]$, and the second uses the contraction of differences under truncation. After $s=O((\log p)^3)$ steps every row has squared norm at most $4/k_0$. By symmetry and Cauchy--Schwarz, every entry of $T^{2s}$ is at most $4/k_0$. A step uses $O(\log p)$ occurrences of $w$, and conjugation by a translation moves the fixed point from zero to $x$.
\end{proof}

\section{Producing the required 3-cycles}\label{sec:finish}
We now obtain the words required by Proposition~\ref{prop:reduce}. For permutations $g,h$ write $U=\supp g$, $V=\supp h$, $I=U\cap V$. Then
\begin{equation}\label{eq:comm}
                |\supp[g,h]|\le3|I|.
\end{equation}
Indeed $gh$ and $hg$ agree outside $I\cup g^{-1}I\cup h^{-1}I$, and their disagreement set has the same size as the support of $(gh)(hg)^{-1}$. When $I=\{x\}$ the commutator is exactly $(x,gx,hx)$, by following those three points. This is the support reduction principle used in \cite{BBS,BHK}.

\subsection{Reduction from a small support}
\begin{lemma}\label{lem:shrink}
Assume $m$ is large enough for Proposition~\ref{prop:mix}. Suppose a nonidentity word $g$ with $O(1)$ occurrences of $w$ and arbitrary shifts moves at most $M/100$ points. There is a 3-cycle expressed as a product of an even number of $O((\log p)^6)$ letters $w_t$.
\end{lemma}
\begin{proof}
Write $U=\supp g$, $k=|U|$ and choose $x\in U$. Set $h=V_x g V_x^{-1}$, $I=U\cap V_x U$, with $V_x$ as in Proposition~\ref{prop:mix}. Then $x\in I$ and
\[
       \E(|I|-1)\le(k-1)^2/M,\qquad
       \Prob(gx\in V_x U)\le(k-1)/M.
\]
By Markov's inequality and the union bound, some choice satisfies both $gx\notin V_x U$ and $|I|\le1+2k^2/M$. Then $h$ moves $x$ but fixes $gx$, so $ghx\ne hgx$. If $2k^2/M<1$ the commutator is a 3-cycle. Otherwise replace $g$ by the nonidentity commutator $[g,h]$. By \eqref{eq:comm} its support size is at most $3+6k^2/M\le12k^2/M$.

The ratio $12k/M$, initially at most $0.12$, is replaced by a value at most its square at each step. Consequently the number of commutator steps, including the last one, is at most $\lceil\log_2\log p\rceil+O(1)$, since $M\le p$. If $L_i$ counts occurrences of $w$, then
\[
                 L_{i+1}\le4L_i+O((\log p)^4).
\]
Summing the geometric series gives $L_{\rm final}=O((\log p)^6)$. The final commutator has zero shift sum and even occurrence count. Pushing its shifts to the right gives the claimed expression.
\end{proof}

\subsection{The initial word}
The initial word comes from a small overlap when $F$ is sparse and from two alternating matchings when $F$ has positive density. All thresholds below are absolute. Fix an absolute threshold $m_0\ge2/\gamma$ so large that, for $m\ge m_0$, Proposition~\ref{prop:mix} holds and $M\ge\epsilon m/8$. Choose
\[
        \xi=\epsilon/3000,\qquad K\ge 4800/\epsilon\ \text{an integer},
        \qquad q=K! .
\]
Thus $3\xi m\le M/100$ and $6m/K\le M/100$ when $m\ge m_0$.

\begin{lemma}\label{lem:seed}
For every sufficiently large prime $p$ and every admissible $F$, some 3-cycle has an expression in an even number of $O((\log p)^6)$ letters $w_t$.
\end{lemma}
\begin{proof}
\emph{Sparse case.} We use the following consequence of Green and Ruzsa \cite[Theorem 1.2]{GR}. For each fixed $C_1$ there exists $\delta>0$ such that, if $|F-F|\le C_1m$ and $m\le\delta p$, then $F$ lies in a progression $\{u+jd:0\le j\le l\}$ with $d\ne0$ and $l<p/2$. Indeed the bound on the progression length divided by $p$ in their theorem tends to zero with $m/p$, uniformly for bounded doubling or difference ratio. Choose $C_1\ge\max(m_0,1+1/\xi)$, fix the corresponding $\delta<1/2$, and assume first $m\le\delta p$.

If $D\le C_1m$, the difference of the two extreme occupied indices in the progression occurs only once as an ordered difference, also modulo $p$ since $2l<p$. Hence for some nonzero $t$ the supports $F,F+t$ meet at exactly one point. Then $[w,w_t]$ is a 3-cycle. This covers all $m<m_0$ in this case since $D\le m^2$.

If $D>C_1m$, then $m\ge m_0$. Summing $|F\cap(F+t)|$ over all $t$ gives $m^2$, so some nonzero $t$ satisfies
\[
                           0<|F\cap(F+t)|\le \xi m .
\]
Otherwise $D\le 1+m/\xi$. The two involutions cannot commute. If they did, they would each preserve the support of the other and therefore preserve the intersection. On this invariant intersection $w_t w$ acts as translation by $2t$, which cannot preserve a nonempty proper subset in prime degree. Thus $[w,w_t]$ is nontrivial and moves at most $3\xi m$ points. Apply Lemma~\ref{lem:shrink}.

\emph{Positive density.} Suppose $m>\delta p$. Take $p$ large enough that $m\ge m_0$. By the finite form of Szemer\'edi's theorem \cite{Sz,Tao}, applied to the representatives of $F$ in $\{1,\ldots,p-1\}$, there is an arithmetic progression of length $q$ and nonzero common difference $d$ in $F$. Here $q$ and $\delta$ were fixed before choosing $p$.

List the vertices of a path as
\[
      x_j=\begin{cases}-jd&j\ \text{even},\\(j+1)d&j\ \text{odd},\end{cases}
                      \qquad 0\le j<p .
\]
The even indices give the nonpositive even multiples of $d$ down to $-(p-1)d$ and the odd ones the positive even multiples up to $(p-1)d$. These list all residues exactly once, with endpoints $0,d$. Keep edge $i$ between $x_{i-1}$ and $x_i$ precisely when $id\in F$. For odd $i$ the endpoints are $d-id,d+id$ and the edge belongs to the matching of $w_d$. For even $i$ the endpoints are $id,-id$ and the edge belongs to that of $w$. These account for all transpositions of the two involutions. After division by $d$, the progression gives $q$ consecutive edge indices. They cannot wrap around through zero because $0\notin F$.

On every component the product $v=w w_d$ forms one cycle. It visits the even indices in increasing order, then the odd indices in decreasing order, cyclically. Indeed at an even index it advances by two when both forward edges exist, and at an odd index it goes back by two when both backward edges exist. At either end the missing edge makes the transition to the opposite parity, with a singleton fixed. In the original coordinates both two-step moves are the translation $T=\tau_{-2d}$.

Let $g=v^q$. Call a component active if its number of vertices does not divide $q$. Its vertices are then all moved by $g$. There is an active component since the long run has at least $q+1$ vertices. Each active component has at least $K$ edges, as every positive integer at most $K$ divides $q$. Since there are $m$ retained edges, the number $b_0$ of active components is at most $m/K$. Their union $U=\supp g$ has size at most $m+b_0<p$.

On $U$ the maps $v,T$ agree except on a set $Z$ of at most $2b_0$ turning points. If $x\in U$ and $x,gx\notin Z$, then $gTx=gvx=vgx=Tgx$. For $x\notin U$ disagreement requires $Tx\in U$. The number of such entrances equals the number of exits from $U$ under $T$, each starting in $Z$. Thus
\[
                 |\supp[g,T]|\le 3|Z|\le 6m/K .
\]
This commutator is nontrivial. The centralizer of the full cycle $T$ consists of its powers, as a commuting permutation is determined by its value at one point. But $g$ is nontrivial and fixes a point. The word $[g,T]$ has only $4q$ occurrences of $w$, an absolute constant. Lemma~\ref{lem:shrink} completes the proof.
\end{proof}

\subsection{From one cycle to all required steps}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:gp} and the parity of $w_E$ give the group assertion. We may assume $p$ sufficiently large, since for bounded $p$ the trivial bound $p!-1$ can be absorbed into the absolute constant in \eqref{eq:weighted}.

Call a nonzero step $d$ available if we have constructed a 3-cycle containing a pair at difference $d$. Translating its entire expression simply shifts all indices $t$ of the letters $w_t$. Given the pair $x,x+d$, conjugation by $w$ changes the step to $f_x(d)$ for $x\in F$ and adds just two letters. All pairs are considered without a prescribed orientation, since we may invert the cycle.

Start from Lemma~\ref{lem:seed}. For $m\ge m_0$, apply Lemma~\ref{lem:good} to an available step, using $O(\log p)$ conjugations to obtain a good step $d$. For $x\in F$ with $x+d\notin F$ the outputs $d+2x$ are distinct and nonzero. Consequently there is a set $J$ of at least $\gamma m$ available steps, each using an even number of $O((\log p)^6)$ letters. For $m<m_0$ take just one step from the initial cycle.

When $m\ge m_0$, there exists an absolute integer $t$ with $|tJ|>m$. Indeed, take $t>3/\gamma$ and apply Cauchy--Davenport, using $|J|-1\ge\gamma m/2$. For $m<m_0$, instead use the set of sums of \emph{at most} $m$ copies of the chosen step, which has $m+1$ points. In either case from each $y\in F$ a path of bounded length with available steps reaches some $z\notin F$. Each edge has a supporting 3-cycle by translation. Conjugate the entire path and its cycles by $w$ to obtain a path from $-y$ to the same $z$. The union of both families of triples is connected, with boundedly many points. Lemma~\ref{lem:connected} therefore supplies a 3-cycle containing $y,-y$ using a bounded number of the supporting cycles and their inverses. Its word still has even occurrence count and length $O((\log p)^6)$ in the letters $w_t$.

Translation now supplies the triples required for all steps in $2\cdot F$. Proposition~\ref{prop:reduce} gives \eqref{eq:weighted}, since the two logarithmic powers are $2+3\cdot6=20$ and $2+6=8$. Taking $S=S_E$ proves the unweighted estimate.
\end{proof}

\section*{Acknowledgement of AI assistance}
This paper was developed in collaboration with OpenAI's ChatGPT and Codex. AI systems generated most of the text and substantial parts of the mathematical arguments, and were used to check the proofs and run finite tests. The author has reviewed and understood parts of the arguments. The proofs do not depend on the computations. No formal verification is claimed.

\end{document}